\RequirePackage{fix-cm}
\documentclass[reqno]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A RECIPROCAL SUM CRITERION FOR THE MIXED WARING–GOLDBACH PROBLEM},
  pdfauthor={Huixi Li and Zhixin Liu},
  pdfsubject={Additive prime number theory},
  pdfkeywords={Waring-Goldbach problem, mixed powers of primes, circle method}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\TT}{\mathbb T}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\kk}{\mathbf k}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\maj}{\mathfrak M}
\newcommand{\minor}{\mathfrak m}
\newcommand{\sing}{\mathfrak S}
\newcommand{\sint}{\mathfrak J}
\newcommand{\sumstar}{\sideset{}{^*}\sum}
\newcommand{\artdoi}[1]{\href{https://doi.org/#1}{\textnormal{doi:}\nolinkurl{#1}}}
\newcommand{\rep}[1]{R^*_{#1}}

\title[The mixed Waring--Goldbach problem]{A RECIPROCAL SUM CRITERION FOR THE MIXED\\WARING--GOLDBACH PROBLEM}

\newcommand{\affiliationlayout}[1]{\raggedright\parindent=0pt\relax\leavevmode\makebox[1.1em][l]{\textsuperscript{#1}}}
\author[Huixi Li]{Huixi Li\textsuperscript{1}}
\thanks{\affiliationlayout{1}School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China.\newline\hspace*{1.1em}\mbox{Email}~\mbox{\href{mailto:lihuixi@nankai.edu.cn}{lihuixi@nankai.edu.cn}}.}
\author[Zhixin Liu]{Zhixin Liu\textsuperscript{2}}
\thanks{\affiliationlayout{2}School of Mathematics,
Tianjin University, Tianjin, China.\newline\hspace*{1.1em}\mbox{Email}~\mbox{\href{mailto:zhixinliu@tju.edu.cn}{zhixinliu@tju.edu.cn}}.}
\date{December 15, 2026}

\makeatletter
\def\@setthanks{\par\parindent=0pt\def\thanks##1{\par\noindent##1\@addpunct.}\thankses}
\let\originalauthors\@setauthors
\renewcommand{\@setauthors}{\vspace{-10pt}\originalauthors\vspace{-3pt}}
\let\originaltitle\@settitle
\renewcommand{\@settitle}{\vspace*{-39pt}\begin{center}\baselineskip14pt\relax\bfseries\@title\end{center}}
\makeatother
\begin{document}
\begin{abstract}
Let $k_1,\ldots,k_r$ be fixed positive integers with
$\sigma=\sum_i 1/k_i>2$. For every sufficiently large locally
admissible $N$, we obtain $\gg_{\kk} N^{\sigma-1}(\log N)^{-r}$
ordered solutions of $N=\sum_i p_i^{k_i}$ in distinct primes.
We use the strong Bombieri--Lang result of OpenAI and the critical
moment estimate of Davidson and Wooley. In the Waring--Goldbach
problem $2k+1$ prime $k$th powers suffice under the local conditions.
For $k=3$, seven cubes suffice for every large odd integer not
divisible by nine. For ascending powers, every sufficiently large
even integer is a sum of four prime powers of degrees $1$ to $4$,
and also of ten prime powers of degrees $2$ to $11$.
\end{abstract}
\maketitle
\vspace{-20pt}

\section{Introduction}

Fix a tuple $\kk=(k_1,\ldots,k_r)$ of positive integers, allowing
repetitions and ones. Put $\sigma=\sum_i 1/k_i$ and let $\rep{\kk}(N)$ count ordered representations
\begin{equation}\label{eq:main}
       N=p_1^{k_1}+\cdots+p_r^{k_r}
\end{equation}
with $p_1,\ldots,p_r$ pairwise distinct primes. We call $N$
\emph{admissible} if, for every integer $q\ge 2$, the congruence
\begin{equation}\label{eq:local}
    x_1^{k_1}+\cdots+x_r^{k_r}\equiv N\pmod q,\qquad
         \gcd(x_1\cdots x_r,q)=1
\end{equation}
is soluble. In particular, $N\equiv r\pmod 2$. An inadmissible
integer may still have representations involving small primes
dividing an obstructing modulus.

Equal exponents give the classical Waring--Goldbach problem.
For Roth's ascending powers in the primes, Br\"udern
\cite[p.~30]{brudern} showed that the twenty exponents $2,\ldots,21$
suffice for all large even integers. We treat both problems as follows.

\begin{theorem}\label{th:main}
Suppose that
\[
                 \frac1{k_1}+\cdots+\frac1{k_r}>2.
\]
Then for every sufficiently large admissible integer $N$ one has
\begin{equation}\label{eq:lb}
      \rep{\kk}(N)\gg_{\kk}\frac{N^{\sigma-1}}{(\log N)^r}.
\end{equation}
Moreover, let $g=\gcd(k_1,\ldots,k_r)$ and put
\begin{equation}\label{eq:height}
 h_\ell=1+v_\ell(g)+\mathbf 1_{\{\ell=2,\,2\mid g\}},
\end{equation}
where $v_\ell$ is the $\ell$-adic valuation. Admissibility is
equivalent to the solubility of \eqref{eq:local} for the moduli
$q=\ell^{h_\ell}$ with $\ell$ prime and $\ell<r$.
\end{theorem}

\newpage
\begin{corollary}[Equal powers]\label{cor:equal}
Let $k\ge2$ and $s=2k+1$. Every sufficiently large $N$ admissible
for $s$ copies of $k$ is a sum of $s$ $k$th powers of pairwise
distinct primes. The number of ordered representations is
$\gg_k N^{1+1/k}(\log N)^{-2k-1}$.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:equal}]
Take $r=s$ and $k_i=k$ in Theorem~\ref{th:main}.\newline Then $\sigma=s/k=2+1/k$.
\end{proof}

For $k=3$, seven cubes suffice for all large odd $N$ with $9\nmid N$,
as also shown by Li and Zhai \cite[Theorem~1]{lizhai}. For $k=4$, nine
fourth powers suffice for all large $N\equiv9\pmod{240}$. Zhao \cite{zhaofour}
obtained thirteen prime fourth powers for $N\equiv13\pmod{240}$.
We verify the two local conditions
in Section~\ref{sec:apps}. The count $2k+1$ is sufficient under
\eqref{eq:local}, with no assertion of minimality.

\begin{corollary}[Ascending powers]\label{cor:ascending}
For $k\ge1$ define
\[
 S(k)=\min\left\{s\ge1:\ \sum_{j=k}^{k+s-1}\frac1j>2\right\}.
\]
For every fixed $s\ge S(k)$, every sufficiently large integer
$N\equiv s\pmod2$ has a representation
\[
                  N=\sum_{j=k}^{k+s-1}p_j^j
\]
by pairwise distinct primes. In particular, $S(1)=4$, $S(2)=10$ and
$S(3)=17$. For $s\ge S(k)+1$ the parity restriction may be dropped.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:ascending}]
For $s\ge S(k)$ we have $s\ge4$, since $1+1/2+1/3<2$.
The consecutive exponents have gcd one. For each odd prime
$\ell<s$, one exponent $j$ is congruent to $1$ modulo $\ell-1$.
Its power map fixes every unit modulo $\ell$. There is another
odd exponent, whose image contains both $1$ and $-1$. After fixing
the other variables at units, we can obtain any residue, since
for every $a$ at least one of $a-1,a+1$ is a unit. This leaves
only parity in the finite test of Theorem~\ref{th:main}.

If $s>S(k)$ and $N$ has the opposite parity to $s$, set
$p_{k+s-1}=2$ and apply the preceding argument to $N-2^{k+s-1}$
with the first $s-1$ exponents. The construction of
Section~\ref{sec:minor} ensures that the other primes exceed $2$.

Direct summation gives the stated values of $S(k)$.
\end{proof}

For example, every sufficiently large even integer admits both
of the following representations, with primes chosen separately
in each equation.
\[
 N=p_1+p_2^2+p_3^3+p_4^4,\qquad
 N=p_2^2+p_3^3+\cdots+p_{11}^{11}.
\]
Li and Zhai \cite[Theorem~2]{lizhai} also obtain the first
representation. The second reduces the twenty terms
in Br\"udern's theorem to ten. Starting with cubes, the seventeen
degrees $3,\ldots,19$ suffice for all sufficiently large odd integers.

The first values of $S(k)$ are

\[
\begin{array}{c|rrrrrrrrrr}
 k &1&2&3&4&5&6&7&8&9&10\\ \hline
 S(k)&4&10&17&23&29&36&42&48&55&61
\end{array}
\]
Thus five consecutive terms starting with degree one, or eleven
starting with degree two, suffice for every sufficiently large
integer of either parity. The number $S(k)$ is the first length
at which the reciprocal sum exceeds two. We make no claim that
it is the smallest possible number of terms.

\newpage
\begingroup
\fontsize{9.85}{11.2}\selectfont
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
For general $k$, put $x=k-\tfrac12$. Then
\[
 (e^2-1)x<S(k)\le
 \left\lceil\sqrt{e^4x^2+(e^4-1)/12}-x\right\rceil .
\]
In particular, $S(k)=(e^2-1)k+O(1)$.
To prove these bounds, observe that for $j\ge1$
\[
 \frac12\log\frac{(j+1/2)^2+1/12}{(j-1/2)^2+1/12}
 <\frac1j<\log\frac{j+1/2}{j-1/2}.
\]
With $t=1/j$ the outer functions vanish at zero. Their derivatives
are $(1-t^2/3)/(1-t^2/3+t^4/9)<1$ and $(1-t^2/4)^{-1}>1$ for
$0<t\le1$. Summing from $j=k$ to $k+s-1$ gives the bounds by
telescoping.

The proof of Theorem~\ref{th:main} uses the strong Bombieri--Lang result stated in the
preprint of OpenAI \cite{vojta} together with Theorem~1.2 of
Davidson and Wooley \cite{dw}. We specify the dependence on these
results in Section~\ref{sec:moments}. The analytic deduction in
Sections~\ref{sec:minor} and~\ref{sec:major} requires only critical
moment bounds for the degrees occurring in $\kk$. The threshold
for $N$ is ineffective.

The role of the number $2$ can be read off from the moments. The sum
of the reciprocals of the available moment orders is $\sigma/2$.
When this exceeds one, H\"older's inequality controls the same
fraction $2/\sigma$ of each factor in the circle method integral.
The remaining fraction yields a power saving on the minor arcs.
At $\sigma=2$ this saving disappears.

\section{The critical moment estimate}\label{sec:moments}

Write $e(t)=\exp(2\pi\mathrm i t)$ and $\TT=\RR/\mathbb Z$, with
Haar measure of total mass one. Define
\[
 M_k(X)=\int_{\TT}\left|\sum_{1\le n\le X} e(\alpha n^k)\right|^{2k}
       \dd\alpha .
\]
We use the estimate
\begin{equation}\label{eq:moment}
                 M_k(X)\ll_{k,\eps} X^{k+\eps}
                    \qquad (X\ge 2,\ \eps>0).
\end{equation}
For $k=1$ this is immediate from orthogonality. For $k=2$, if
$r_2(n)$ denotes the number of representations of $n$ as a sum of
two integer squares, then
\[
 M_2(X)\le \sum_{n\le 2X^2}r_2(n)^2
       \le 16\sum_{n\le 2X^2}\tau(n)^2\ll_\eps X^{2+\eps},
\]
where $\tau$ is the divisor function.

For $k\ge3$ the geometric input enters as follows. Let $V/\QQ$ be a
smooth, projective, geometrically integral variety of positive
dimension with big canonical bundle. Apply the strong
Bombieri--Lang statement of \cite{vojta} with empty boundary and
both fields equal to $\QQ$. It gives a proper closed exceptional
locus $Z$ outside which $V$ has only finitely many rational points.
If necessary, replace $Z$ by the union of its finitely many Galois
conjugates. Since $V$ is geometrically irreducible and of positive
dimension, adjoining the finite set $V(\QQ)\setminus Z$ still
leaves a proper closed subset. Thus $V(\QQ)$ is not Zariski dense.
This is precisely the weak Bombieri--Lang hypothesis in
\cite[Conjecture~1.1]{dw}.

Under that hypothesis, Davidson and Wooley
\cite[Theorem~1.2]{dw} prove
\[
                 M_k(X)\ll_{k,d}X^{k+2/d}
                  \qquad (k\ge3,\ d\ge2),
\]
for integers $k,d$. Taking $d\ge\max(2,\lceil2/\eps\rceil)$ gives
\eqref{eq:moment}. This is the only use of the geometric input.

\par\endgroup
\newpage
\section{The minor arcs}\label{sec:minor}

We prove Theorem~\ref{th:main} assuming \eqref{eq:moment} for
$k\in\{k_1,\ldots,k_r\}$. All implied constants may depend on $\kk$.
Choose $t>0$ so that $c_i=3^{-i}t$ satisfy $\sum_i c_i^{k_i}=1$.
Such a $t$ exists and is unique by strict monotonicity. Put
\[
 X_i=N^{1/k_i},\qquad P_i=\tfrac23c_iX_i,\qquad
 f_i(\alpha)=X_i^{-1}\sum_{P_i\le p<2P_i} e(\alpha p^{k_i}),
\]
where $p$ runs through the primes. For equal exponents the intervals
$[P_i,2P_i)$ are disjoint by the choice of the $c_i$. For unequal
exponents their scales separate as $N$ tends to infinity.
Consequently
\begin{equation}\label{eq:count}
 \rep{\kk}(N)\ge N^\sigma I(N),\qquad
 I(N)=\int_{\TT}e(-N\alpha)\prod_{i=1}^r f_i(\alpha)\dd\alpha
\end{equation}
for all sufficiently large $N$. In fact $N^\sigma I(N)$ counts the
representations in these intervals exactly.

By orthogonality, $M_k(X)$ counts the solutions of
$\sum_{j=1}^k n_j^k=\sum_{j=1}^k m_j^k$ with all variables in $[1,X]$.
Restricting the variables to primes in a subinterval can only
decrease the count. Thus \eqref{eq:moment} gives
\begin{equation}\label{eq:scaled}
    \int_{\TT}|f_i(\alpha)|^{2k_i}\dd\alpha
    \le X_i^{-2k_i}M_{k_i}(2P_i)\ll_\eps N^{-1+\eps}.
\end{equation}

Let $L=\log N$, $K=\max_i k_i$, $\delta=1/(20K)$ and $B=L^A$,
where $A$ is a sufficiently large constant. For $\alpha\in\TT$ put
\[
 D(\alpha)=\min_{\substack{q\ge1,\ a\in\mathbb Z\\(a,q)=1}}
                 \{q+N|q\alpha-a|\}.
\]
We take $\maj=\{D\le B\}$ as our major arcs. To absorb the factor
$N^\eps$ in \eqref{eq:scaled}, we first work on
$\minor=\{D>N^\delta\}$, where pointwise power savings are available.
We then estimate the intermediate arcs directly.

\subsection{A power saving away from the major arcs}
Dirichlet's approximation theorem gives coprime integers $a,q$ with
$1\le q\le N^{1-\delta/2}$ and $|q\alpha-a|<N^{-1+\delta/2}$.
If $\alpha\in\minor$, then $q>N^\delta/2$ for large $N$. By the
bounds of Vinogradov and Harman, in the form recorded in
\cite[(1.3) and (1.4)]{kumweyl}, for any $\xi>0$ we have
\[
 |f_i(\alpha)|\ll_\xi N^\xi
 \begin{cases}
 (q^{-1}+P_i^{-2/5}+q/P_i)^{1/2}, & k_i=1,\\
 (q^{-1}+P_i^{-1/2}+q/P_i^{k_i})^{4^{1-k_i}}, & k_i\ge2.
 \end{cases}
\]
Since $P_i^{k_i}\asymp N$, each parenthesis is $O(N^{-\delta/2})$.
Taking $\xi=\eta=(\delta/4)\min(1/2,4^{1-K})$ gives
$\sup_{\minor}|f_i|\ll N^{-\eta}$ for every $i$.

Put $\lambda=2/\sigma$ and $\theta_i=1/(\sigma k_i)$.
Then $\sum_i\theta_i=1$ and $2k_i\theta_i=\lambda<1$.
Applying H\"older's inequality to the factors $|f_i|^\lambda$
and using \eqref{eq:scaled}, we obtain
\begin{equation}\label{eq:holder}
\begin{aligned}
 \int_{\minor}\prod_i|f_i(\alpha)|\dd\alpha
 &\le \prod_i\bigl(\sup_{\minor}|f_i|\bigr)^{1-\lambda}
        \prod_i\left(\int_{\TT}|f_i(\alpha)|^{2k_i}\dd\alpha\right)^{\theta_i}\\
 &\ll_\eps N^{-1-r\eta(1-\lambda)+\eps}
   =o(N^{-1}L^{-r}),
\end{aligned}
\end{equation}
on choosing $0<\eps<r\eta(1-\lambda)$.

\newpage
\subsection{The intermediate arcs}
For $T=2^j B$ with $j\ge0$ and $T<N^\delta$, let
\[
 \mathcal E_T=\{\alpha:T<D(\alpha)\le\min(2T,N^\delta)\}.
\]
A minimizing pair $a,q$ has $q\le2T$ and
$|\alpha-a/q|\le 2T/(qN)$. Summing these arc lengths over reduced
fractions gives $|\mathcal E_T|\ll T^2/N$.
Apply Kumchev's estimate \cite[Theorem~2]{kumweyl} with
$Q=C_{\kk}T$ and $\nu=1/20$ in place of his $\eps$.
For a sufficiently large fixed $C_{\kk}$ and all large $N$,
\[
 q\le Q\le P_i,\qquad |q\alpha-a|<QP_i^{-k_i},\qquad
 q+P_i^{k_i}|q\alpha-a|\asymp T.
\]
It follows that, for some absolute $C$,
\begin{equation}\label{eq:inter}
 |f_i(\alpha)|\ll T^{1/2}P_i^{-9/20+\nu}
        + L^C T^{-1/2+\nu}\ll L^C T^{-9/20},
\end{equation}
since $T\le N^\delta\ll P_i^{1/20}$.

For $r=3$ or $4$ the measure bound alone does not suffice. Put
$b=\max(0,5-r)$. The inequality $\sigma>2$ forces $r\ge3$ and at
least $b$ linear terms. Indeed, there are at least two for $r=3$
and at least one for $r=4$. For each of $b$ such terms, Parseval
gives $\|f_i\|_2\ll N^{-1/2}$. Applying H\"older's inequality with
these $b$ factors in $L^2$ and using \eqref{eq:inter} for the rest,
we find that
\begin{align*}
 \int_{\mathcal E_T}\prod_i|f_i(\alpha)|\dd\alpha
 &\ll N^{-b/2}|\mathcal E_T|^{1-b/2}
               (L^C T^{-9/20})^{r-b}\\
 &\ll N^{-1}L^{Cr}T^{2-b-9(r-b)/20}.
\end{align*}
The exponent of $T$ is $-9/20$ for $r=3$, $-7/20$ for $r=4$
and at most $-1/4$ for $r\ge5$. Summing over $T$ and taking
$A>4(Cr+r)$, we conclude from \eqref{eq:holder} that
\begin{equation}\label{eq:minor}
        \int_{\TT\setminus\maj}\prod_i|f_i(\alpha)|\dd\alpha
                 =o(N^{-1}L^{-r}).
\end{equation}

\section{The major arcs and the local conditions}\label{sec:major}

\subsection{The main term}
A star on a sum denotes restriction to reduced residue classes.
Put $J_i=[2c_i/3,4c_i/3]$ and define
\begin{align*}
 C_i(q,a)&=\frac1{\ph(q)}\sumstar_{x\bmod q}e(ax^{k_i}/q),\\
 B_N(q)&=\sumstar_{a\bmod q}e(-aN/q)\prod_i C_i(q,a),\qquad B_N(1)=1.
\end{align*}
For large $N$ the arcs $\alpha=a/q+u/N$ with $q(1+|u|)\le B$
and $(a,q)=1$ are disjoint modulo one. On such an arc the
Siegel--Walfisz theorem and partial summation give, for any fixed
$H>0$,
\[
 Lf_i(\alpha)= C_i(q,a)V_{i,N}(u)+O_H(L^{-H}),\qquad
 V_{i,N}(u)=\int_{J_i}\frac{L\,e(ut^{k_i})}{\log(X_it)}\dd t.
\]
Indeed $P_i>B$, so only reduced classes occur. Summing over
classes and applying partial summation costs at most
$O(q(1+|u|)L)=O(L^{A+1})$ in the normalized error, which can
be absorbed by taking a sufficiently large logarithmic saving.

\newpage
Since $J_i$ is bounded away from zero, integration by parts gives
$V_{i,N}(u)\ll(1+|u|)^{-1}$ uniformly in $N$. For each fixed $u$,
\[
        V_{i,N}(u)\longrightarrow V_i(u)
         = k_i\int_{J_i} e(ut^{k_i})\dd t .
\]
The measure of $\maj$ is $O(B^2/N)$. Taking $H>2A+1$ and using
\eqref{eq:minor}, we obtain
\[
 NL^r I(N)=\sum_{q\le B}B_N(q)
       \int_{|u|\le B/q-1}e(-u)\prod_i V_{i,N}(u)\dd u+o(1).
\]
We shall prove below that $\sum_q\sup_N|B_N(q)|<\infty$.
This bound and the integrable majorant $(1+|u|)^{-r}$ allow
us to extend both ranges and pass to the limiting integrals. Hence
\begin{equation}\label{eq:box}
 N^\sigma I(N)=
 \frac{N^{\sigma-1}}{L^r}\bigl(\sing(N)\sint+o(1)\bigr),
\end{equation}
where
\[
 \sing(N)=\sum_{q\ge1}B_N(q),\qquad
 \sint=\int_{\RR} e(-u)\prod_i V_i(u)\dd u .
\]
The substitution $s=t^{k_i}$ and Fourier inversion identify $\sint$
with the value at $1$ of the convolution of the functions
$s^{1/k_i-1}\mathbf 1_{J_i^{k_i}}(s)$, where
$J_i^{k_i}=\{t^{k_i}:t\in J_i\}$. Each function is positive on a
neighbourhood of $c_i^{k_i}$, and $\sum_i c_i^{k_i}=1$. Thus
$\sint>0$.

\subsection{The singular series}
The Chinese remainder theorem shows that $B_N$ is multiplicative.
Fix a prime $\ell$. With $g$ and $h_\ell$ as in
Theorem~\ref{th:main}, choose $j$ with
$v_\ell(k_j)=v_\ell(g)=v$. For $m>h_\ell$, set $w=m-1-v$.
The binomial theorem gives
\begin{equation}\label{eq:binom}
 (1+\ell^w)^{k_j}\equiv 1+(k_j/\ell^v)\ell^{m-1}\pmod{\ell^m}.
\end{equation}
If $v=0$, then $2w\ge m$. If $v>0$, the term of degree $t\ge2$
in $\ell^w$ has valuation at least $v-v_\ell(t)+tw\ge m$,
since $(t-1)w-v_\ell(t)\ge1$ for odd $\ell$ and also for
$\ell=2$ when $w\ge2$. The latter condition follows from
\eqref{eq:height} when $\ell=2$ and $v>0$.

For $\ell\nmid a$, replace $x$ in $C_j(\ell^m,a)$ by
$x(1+\ell^w)^u$ and average over $0\le u<\ell$. For each unit $x$,
\eqref{eq:binom} gives a complete sum of a nontrivial additive
character modulo $\ell$. Hence
\begin{equation}\label{eq:vanish}
         C_j(\ell^m,a)=0,\qquad B_N(\ell^m)=0\quad(m>h_\ell).
\end{equation}
At the prime level, multiplicative character orthogonality gives
\[
  (\ell-1)C_i(\ell,a)=
       \sum_{\chi^{k_i}=\chi_0}\ \sum_{y\in\mathbb F_\ell^\times}
                      \chi(y)e(ay/\ell),
\]
where $\chi_0$ is the principal character. The inner sum is $-1$
for $\chi_0$ and has modulus $\sqrt\ell$ otherwise.
Thus $C_i(\ell,a)\ll\ell^{-1/2}$, with the sharper value
$-1/(\ell-1)$ for a linear term. Recalling the $b$ linear terms
used in Section~\ref{sec:minor}, we obtain
\[
        |B_N(\ell)|\ll \ell^{1-(r+b)/2}\le\ell^{-3/2}.
\]
Since $h_\ell=1$ for all but finitely many primes, we deduce from
\eqref{eq:vanish} that
\[
  \sum_{q\ge1}\sup_N |B_N(q)|
  \le \prod_\ell\left(1+\sum_{m=1}^{h_\ell}
              \sup_N |B_N(\ell^m)|\right)<\infty .
\]

\newpage
\begingroup
\setlength{\baselineskip}{13.2pt}
\setlength{\abovedisplayskip}{9pt}
\setlength{\belowdisplayskip}{9pt}
\subsection{Positivity and the finite test}
Let $U_N(q)$ denote the number of solutions of \eqref{eq:local}
modulo $q$. Expanding the congruence by additive characters and
grouping fractions according to their reduced denominators gives
\[
    \frac{\ell^h U_N(\ell^h)}{\ph(\ell^h)^r}
          =\sum_{m=0}^h B_N(\ell^m) \qquad(h\ge1).
\]
The right hand side is constant for $h\ge h_\ell$. Thus a unit
solution modulo $\ell^{h_\ell}$ suffices for solubility at every
power of $\ell$, and
\begin{equation}\label{eq:localprod}
       \sing(N)=
       \prod_\ell\frac{\ell^{h_\ell}U_N(\ell^{h_\ell})}
                            {\ph(\ell^{h_\ell})^r}.
\end{equation}

If $\ell\ge r$, then $\ell$ is odd and $\ell\nmid g$, since
otherwise $\sigma\le r/\ell\le1$. Hence $h_\ell=1$.
Put $A_i=\{x^{k_i}:x\in\mathbb F_\ell^\times\}$. Then
\[
 \sum_i|A_i|=\sum_i\frac{\ell-1}{\gcd(k_i,\ell-1)}
                 \ge(\ell-1)\sigma>2(\ell-1).
\]
The Cauchy--Davenport theorem now yields
\[
   |A_1+\cdots+A_r|\ge
   \min\{\ell,\ \textstyle\sum_i|A_i|-r+1\}=\ell .
\]
This proves the finite test by the Chinese remainder theorem.
For admissible $N$, each fixed local factor in
\eqref{eq:localprod} takes only finitely many positive values.
At large primes the factors are $1+O(\ell^{-3/2})$ uniformly in
$N$. Consequently $\sing(N)\gg_{\kk}1$, and \eqref{eq:count}
and \eqref{eq:box} give \eqref{eq:lb}. This completes the proof
of Theorem~\ref{th:main}.\qed

\section{Applications}\label{sec:apps}

\subsection{Representations by prime powers}
For each tuple in Table~\ref{tab:cases}, every sufficiently large
$N$ in the indicated classes has $\gg_{\kk} N^{\sigma-1}(\log N)^{-r}$
ordered representations by distinct primes. The notation $d^{[a]}$
means $a$ copies of $d$. No additional powers of two are needed.

\par\endgroup
\newpage
\begin{table}[htbp]
\caption{Exponent tuples and their local conditions.}\label{tab:cases}
\centering\small
\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcl@{}}
\toprule
$\kk$ & $\sigma$ & Admissible $N$\\
\midrule
$(1,2,3,3)$ & $13/6$ & Even\\
$(1,2,3,4)$ & $25/12$ & Even\\
$(1,2,3,5)$ & $61/30$ & Even\\
$(1,3^{[4]})$ & $7/3$ & Odd\\
\midrule
$(2,2,2,3,3)$ & $13/6$ & Odd\\
$(2,2,2,3,4)$ & $25/12$ & $N\equiv3,5\pmod6$\\
$(2,2,3,3,4,4)$ & $13/6$ & Even\\
$(2,2,3,3,5,5)$ & $31/15$ & Even\\
$(2,2,3,3,3,4)$ & $9/4$ & Even\\
$(2,2,3^{[4]})$ & $7/3$ & Even\\
$(2,3^{[5]})$ & $13/6$ & Even\\
$(2,3^{[4]},4)$ & $25/12$ & Even\\
$(2,3^{[4]},5)$ & $61/30$ & Even\\
$(2,3^{[6]})$ & $5/2$ & Odd\\
$(2,3^{[5]},4)$ & $29/12$ & Odd\\
$(3,4^{[9]})$ & $31/12$ & $N\in\mathcal A$\\
\midrule
$(2,3,\ldots,11)$ & $55991/27720$ & Even\\
$(3,4,\ldots,19)$ & $158899519/77597520$ & Odd\\
$(3^{[7]})$ & $7/3$ & Odd, $9\nmid N$\\
$(3^{[8]})$ & $8/3$ & Even\\
$(4^{[9]})$ & $9/4$ & $N\equiv9\pmod{240}$\\
\bottomrule
\end{tabular*}
\par\smallskip
$\mathcal A=\{N:2\mid N,\ 3\nmid N,\ N\not\equiv4\pmod5\}$.
\end{table}

For the mixed tuples of length at most seven, $g=1$. Apart from
$(2,2,2,3,4)$, each has two cubes or a linear term and a cube.
Both maps permute the units modulo $3$ and $5$, and every residue
is a sum of two units. For $(2,2,2,3,4)$ the only odd prime to
test is $3$, where $4\pm1$ gives $0$ or $2$. For $(3,4^{[9]})$,
the fourth powers are $1$ modulo $3$ and $5$, while the cube runs
through the units. Modulo $7$, three copies of $\{1,2,4\}$ already
sum to the whole field. The consecutive tuples follow from
Corollary~\ref{cor:ascending}.

Unit cubes modulo $9$ are $\pm1$. Seven signs give precisely the
nonzero classes and eight give all classes. Cubing permutes the
units modulo $5$, and eight signs also suffice modulo $7$.
Unit fourth powers are $1$ modulo $16,3,5$, and the argument
modulo $7$ above applies. This gives the last three rows.

More generally, the tuple $(2,3^{[4]},u,v)$ gives every sufficiently
large odd integer whenever $u,v\ge2$ are fixed and $1/u+1/v>1/6$.
The first five terms contribute $11/6$ to $\sigma$, and two of
the cubes suffice for the local test at $3$ and $5$.

\newpage
\subsection{Local conditions for \texorpdfstring{$2k+1$}{2k+1} equal powers}
For completeness we make the admissibility condition in
Corollary~\ref{cor:equal} explicit. Put $s=2k+1$ and
$K(k)=\prod_{\ell-1\mid k}\ell^{h_\ell}$, with the product over
primes. One needs $N\equiv s\pmod{K(k)}$ and, whenever
$2k=\ell^v(\ell-1)$ for an odd prime $\ell$ and $v\ge1$, one also needs, for some integer $j$,
\[
    N\equiv s-2j\pmod{\ell^{v+1}}\quad(0\le j\le s).
\]
There are no other conditions. For example, at $k=10$ one must
test sums of twenty-one signs modulo $25$.

To see this, the unit $k$th powers are all $1$ at the prime powers
in $K(k)$, by the structure of the unit groups. At any other
prime $\ell$, put $t=\ell^{v_\ell(k)}$, $d=\gcd(k,\ell-1)$ and
$m=(\ell-1)/d\ge2$. The unit $k$th powers modulo $q=\ell t$ form
a subgroup $A$ of order $m$ mapping bijectively onto its reduction
modulo $\ell$. Thus distinct elements of $A$ differ by units.

We use Chowla's sumset inequality. If $B,C$ are nonempty sets
modulo $q$ and distinct elements of $C$ differ by units, then $|B+C|\ge\min(q,|B|+|C|-1)$. Indeed,
translate $C$ to contain zero. Unless $|C|=1$ or $B$ is the whole
group, there is $b\in B$ with $b+C\not\subseteq B$, since any
nonzero member of $C$ generates the additive group. Replace $B,C$
by $B\cup(b+C),C\cap(B-b)$. The sum of the sizes is unchanged.
Since $(b+C)+(C\cap(B-b))\subseteq B+C$, the sumset cannot
increase, and the second set is smaller and nonempty. Induction proves the assertion.

Writing $sA$ for the $s$-fold sumset, we get $|sA|\ge\min(q,1+s(m-1))$. If $m\ge3$, then
$2d(m-1)\ge\ell$ and $k\ge td$, so $sA$ is the whole group.
If $m=2$, then $A=\{1,-1\}$. These signs cover every residue
when $s+1\ge q$, which holds if $k\ge2td$ or $t=1$.
Since $td\mid k$, the remaining case is $k=td$ and $t>1$,
giving precisely the additional test above.

\section{Two independent approaches to the cubic sixth moment}\label{sec:comparison}
The present work and that of Li and Zhai \cite{lizhai} were
carried out independently. Both papers treat sums of seven prime
cubes and the equation $N=p_1+p_2^2+p_3^3+p_4^4$. For both problems,
Li and Zhai \cite[Theorems~1 and~2]{lizhai} obtain asymptotic
formulae with and without the requirement that the primes be
distinct. Both papers use the cubic sixth moment estimate
\cite[Theorem~3]{lizhai}
\[
 \int_0^1\left|\sum_{1\le n\le X} a_n e(\alpha n^3)\right|^6\dd\alpha
      \le M_3(X)\ll_\eps X^{3+\eps}\qquad(|a_n|\le1).
\]
The two proofs of this estimate use different methods.
Li and Zhai use a finite obstruction for integral matrices
\cite[Proposition~7.1]{lizhai}, derived from Theorem~2.1 of
OpenAI's \emph{The $abc$ conjecture} \cite{abc}. As they note on
page~3, they do not invoke the $abc$ conjecture itself.

In Section~\ref{sec:moments} we deduce weak Bombieri--Lang from the strong form
\cite{vojta} and apply Davidson and Wooley \cite[Theorem~1.2]{dw}
to obtain \eqref{eq:moment}. Its cubic case gives the same sixth
moment bound, since orthogonality and the triangle inequality
bound the weighted integral by $M_3(X)$.

\newpage
\section*{Use of generative AI}
\href{https://chatgpt.com/}{ChatGPT}
(OpenAI) was used to develop and check parts of the mathematical
argument, to identify references and to draft and revise the
English text from a Chinese manuscript. It also generated the
code used to verify the finite congruence calculations in
Table~\ref{tab:cases}.

\renewcommand{\bibliofont}{\fontsize{9.55}{12.7}\selectfont\raggedright}


\begin{thebibliography}{99}

\bibitem{brudern}
J. Br\"udern,
\href{https://www.rivmat.unipr.it/vols/2021-12-1/02-brudern.html}{\emph{Roth's ascending powers in the primes}},
Riv. Mat. Univ. Parma (N.S.) \textbf{12} (2021), 29--40.

\bibitem{dw}
M. Davidson and T.~D. Wooley,
\emph{Bombieri--Lang, Hypothesis $K^*$, and Waring's problem},
preprint, \href{https://hexagonmath.org/pdf/2612.01182v1}{Hexagon 2612.01182v1} (2026).

\bibitem{kumweyl}
A.~V. Kumchev,
\emph{On Weyl sums over primes and almost primes},
Michigan Math. J. \textbf{54} (2006), 243--268.
\artdoi{10.1307/mmj/1156345592}.

\bibitem{lizhai}
Jiamin Li and S. Zhai,
\emph{Waring--Goldbach for cubes and Prachar},
preprint, \href{https://hexagonmath.org/pdf/2612.02121v2}{Hexagon 2612.02121v2} (2026).

\bibitem{abc}
OpenAI,
\emph{The $abc$ conjecture},
\href{https://github.com/openai/math/blob/main/preprints/The-abc-conjecture-December-11-2026/README.md}{OpenAI Math Release preprint},
11 December 2026.

\bibitem{vojta}
OpenAI,
\emph{Vojta's conjecture and strong Bombieri--Lang},
\href{https://github.com/openai/math/blob/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/README.md}{OpenAI Math Release preprint},
11 December 2026. See also the
\href{https://github.com/openai/math/blob/main/lean/docs/383.md}{statement of scope}
and the \href{https://github.com/openai/math/blob/main/lean/ComparatorChallenges/TruncatedVojta.lean}{strong Bombieri--Lang statement, part (i)}.

\bibitem{zhaofour}
L. Zhao,
\emph{On the Waring--Goldbach problem for fourth and sixth powers},
Proc. Lond. Math. Soc. (3) \textbf{108} (2014), 1593--1622. \artdoi{10.1112/plms/pdt072}.
\end{thebibliography}
\end{document}